\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[title]{appendix}
\usepackage{needspace}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\pdftrailerid{}
\hypersetup{
  pdfauthor={Peter Graham},
  pdftitle={A classification-free count of reflection factorizations of Coxeter elements, answering Douvropoulos}
}
\DeclareUnicodeCharacter{2081}{\ensuremath{{}_1}}
\DeclareUnicodeCharacter{2082}{\ensuremath{{}_2}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{inputthm}{Theorem}

\newcommand{\C}{\mathbb{C}}
\newcommand{\cA}{\mathcal{A}}

\title{A classification-free count of reflection factorizations\\ of Coxeter elements, answering Douvropoulos}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove uniformly, without the Shephard--Todd classification, that a Coxeter element $c$ of an irreducible finite complex reflection group $W$ has exactly $n!\,h^n/|W|$ shortest factorizations into reflections, where $n$ is the rank and $h$ the Coxeter number, and that the braid group acts transitively on them by Hurwitz moves. David Bessis proved both statements case by case. Theo Douvropoulos asked for a proof of the count for all types, preferably by the geometry of the Lyashko--Looijenga map; ours is of this kind. The orbits of $W$ form a copy of $\C^n$, in which the reflecting hyperplanes become a hypersurface, the discriminant, and this map sends a line $z\mapsto a+zb$, in a direction $b$ determined by $c$, to the $n$ values of $z$ where it meets the discriminant. Following Eduard Looijenga and Bessis, we attach a factorization to each generic line, and show that every shortest factorization comes from exactly one line with the values $z=0,1,\dots,n-1$. The theorem is checked in Lean, assuming two classical theorems of invariant theory.

This work has not yet been reviewed by experts. The proofs, the Lean formalization and the text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}

In the symmetric group $S_{n+1}$ the reflections are the transpositions and the Coxeter elements are the $(n+1)$-cycles. Such a cycle is a product of $n$ transpositions in $(n+1)^{n-1}$ ways, all related by moves replacing neighboring factors $r,s$ by $s,\,s^{-1}rs$. This is a case of a theorem of Bessis \cite[Proposition~7.6]{bessis2015} on all irreducible complex reflection groups with a Coxeter element, proved type by type along the Shephard--Todd classification. For the count, Douvropoulos \cite{douv2024} wrote: ``It is still an open problem to find a proof that works for all types, and even better one that relies on the geometry of the LL [Lyashko--Looijenga] map''. We give such a proof, for the transitivity as well as the count.

Let $V=\C^n$ with $n\ge1$, and let $W\ne1$ be a finite irreducible subgroup of $GL(V)$ generated by \emph{reflections}, elements whose fixed space is a hyperplane. Let $R$ be the set of all reflections in $W$ and $\cA$ the set of their fixed hyperplanes, the \emph{mirrors}. The \emph{Coxeter number} is $h=(|R|+|\cA|)/n$. A vector is \emph{regular} if it lies on no mirror. A \emph{Coxeter element} \cite[Definition~3.1]{cd2023} is a $c\in W$ with $cv=e^{2\pi i/h}v$ for some regular vector $v$. A \emph{factorization} of $c$ is a tuple $(r_1,\dots,r_n)\in R^n$ with $r_1\cdots r_n=c$. A \emph{Hurwitz move} replaces two neighboring entries $r,s$ by $s,\,s^{-1}rs$. These moves and their inverses generate an action of the braid group on $n$ strands \cite[Definition~6.19]{bessis2015}.

\begin{theorem}\label{thm:main}
Let $c$ be a Coxeter element of $W$.
\begin{enumerate}
\item[\textup{(a)}] Any two factorizations of $c$ are related by Hurwitz moves and their inverses.
\item[\textup{(b)}] The entries of each factorization of $c$ generate $W$, and $c$ is not a product of fewer than $n$ reflections in $W$.
\item[\textup{(c)}] The number of factorizations of $c$ is $n!\,h^n/|W|$. In particular, $c$ has a factorization.
\end{enumerate}
The proof uses Theorems~\ref{thm:A} and~\ref{thm:B} of Section~\ref{sec:inv}, due to Shephard--Todd, Chevalley and Steinberg, and to Orlik--Solomon and Terao.
\end{theorem}

Only the proof is new. Parts (a) and (c) are \cite[Proposition~7.6]{bessis2015}, where the exceptional types are treated by computer; the bound in (b) is in \cite[Section~7]{bessis2015}, and generation follows from (a) and \cite[Theorem~4.4]{bessis2015}. By the classification, every irreducible group generated by $n$ reflections (a \emph{well-generated} group) has a Coxeter element \cite[Theorem~2.4]{bessis2015}.

\emph{Idea of the proof.} Let $v$ be the regular vector in the definition of $c$. By Theorem~\ref{thm:A} the orbit space $V/W$ is a copy of $\C^n$. With $f\colon V\to\C^n$ the quotient map, put $b=f(v)$. The \emph{discriminant} is the image of the mirrors. A line is a map $z\mapsto a+zb$, given by $a$. The Lyashko--Looijenga map $\mathrm{LL}$ sends it to the $n$ values of $z$, with multiplicity, where it meets the discriminant.

If these values have distinct real parts, follow solutions $x=F(z)$ of $f(x)=a+zb$ around them. Going around one value changes the solution by a reflection, and the $n$ reflections multiply to $c$. They form the \emph{label} of the line, as in \cite{looijenga1974} and \cite[Sections~6 and~7]{bessis2015}. We prove that every factorization is the label of exactly one line with the values $0,1,\dots,n-1$.

That each factorization is a label is the harder half. Given $r_1,\dots,r_n$, we need a holomorphic multivalued function with this monodromy that grows slowly at $0,\dots,n-1$ and like $z^{1/h}v$ at infinity. As $W$ is finite, it preserves a norm on $V$, so one integral estimate and the Riesz representation theorem give this function. The equation $f(F)=a+zb$ then holds automatically. That such a line is determined by its label follows by applying the invariants of $W$ to the difference of two solutions.

The other steps are due to Looijenga, Bessis and Douvropoulos (Section~\ref{sec:proof}): moving a line changes its label by Hurwitz moves, which gives (a), and B\'ezout's theorem counts the lines, which gives (c). Neither Theorem~\ref{thm:A} nor~\ref{thm:B} needs the classification (Section~\ref{sec:inv}).

\emph{Earlier work.} Bessis \cite[Theorems~7.5 and~7.20]{bessis2015} deduced the correspondence between lines and factorizations from the case-by-case Proposition~7.6. Chapter~8 of Douvropoulos's thesis \cite{douv2017} outlines a uniform proof, assuming (a), a property of stabilizers of points known case by case, and a lemma on multiplicities of $\mathrm{LL}$ ``for which we have no uniform proof''. We assume none of these. For the simply laced real types $A$, $D$ and $E$, lines correspond to distinguished bases of vanishing cycles, up to signs. This bijection is due to Looijenga \cite[Theorem~3.6]{looijenga1974} for type $A$ and to Deligne \cite{deligne1974} for all three; Hertling and Roucairol \cite[Theorem~7.1]{hr2018} reprove it with F-manifolds. By definition these bases form one braid orbit, so (a) does not follow.

Finite real groups had uniform proofs of (a) by Deligne \cite{deligne1974}, crediting Tits and Zagier, by Bessis \cite[Proposition~1.6.1]{bessis2003} and, for all Coxeter groups, by Igusa and Schiffler \cite{is2010} and Baumeister, Dyer, Stump and Wegener \cite{bdsw2014}. Those of (c) are due to Michel \cite{michel2016} for Weyl groups, Douvropoulos \cite{douv2023}, Chapuy and Douvropoulos \cite{cd2022} and, with some non-uniform inputs, Galashin, Lam, Trinh and Williams \cite{gltw2024}.

For complex groups, Lewis \cite{lewis2020} wrote that for (a) ``the only known proofs are case-by-case''. Chapuy and Douvropoulos \cite{cd2023} prove a weighted form of (c) using the classification, and Michel \cite{michel2023} some cases, the exceptional ones by computer. The proof of (c) in \cite{douv2023} is uniform except for two facts about Hecke algebras known case by case. We know of no earlier uniform proof of (a) or (c) for all types.

\section{Invariants and degrees}\label{sec:inv}

We use two classical theorems, valid for every finite group $W$ generated by reflections of $V$. For $H\in\cA$ let $\alpha_H$ be a linear form with kernel $H$ and $e_H$ the order of the pointwise stabilizer of $H$.

\begin{inputthm}[Shephard--Todd \cite{st1954}, Chevalley \cite{chevalley1955}, Steinberg \cite{steinberg1960}]\label{thm:A}
The algebra of $W$-invariant polynomials on $V$ is generated by $n$ algebraically independent homogeneous polynomials $f_1,\dots,f_n$. Their degrees $d_i$ satisfy $\prod d_i=|W|$ and $\sum(d_i-1)=|R|$. The determinant of $(\partial f_i/\partial x_j)$ is a nonzero multiple of $\prod_H\alpha_H^{e_H-1}$.
\end{inputthm}

\begin{inputthm}[Orlik--Solomon \cite{os1980}, Terao \cite{terao1980}]\label{thm:B}
There are $n$ homogeneous $W$-equivariant polynomial maps $X_1,\dots,X_n\colon V\to V$ whose degrees $m_j$ satisfy $\sum m_j=|\cA|$ and for which $\det(X_1,\dots,X_n)$ is a nonzero multiple of $\prod_H\alpha_H$.
\end{inputthm}

Both are stated in \cite[Sections~1, 4 and~6]{rs2019} and proved without the classification in \cite[Theorem~11.1, Propositions~12.1 and~15.4, Theorem~15.5]{broue2008}. If $x$ is regular, the $X_j(x)$ form a basis of $V$, and an element fixing $x$ fixes them all. So $W$ acts freely on the regular vectors.

Let $f=(f_1,\dots,f_n)\colon V\to\C^n$. It is surjective and proper, because every polynomial on $V$ is integral over the invariants. Its fibers are the $W$-orbits, because the invariants of a finite group separate orbits. The entries of the matrix $(df_i(X_j))$ are invariant, so
\begin{equation}\label{eq:M}
(df_i(X_j))_{ij}=M\circ f,\qquad \Delta:=\det M,
\end{equation}
for a matrix $M$ of polynomials on $\C^n$. Here $\Delta(f(x))$ is the product of the determinants in Theorems~\ref{thm:A} and~\ref{thm:B}, so it is nonzero exactly when $x$ is regular. By Theorem~\ref{thm:A}, $df$ is invertible at regular points. So $f$ is a covering with group $W$ over $\{\Delta\ne0\}$. As $\Delta\circ f$ is homogeneous, $\Delta$ is weighted homogeneous of weight $\sum(d_i-1)+\sum m_j=|R|+|\cA|=nh$ if the $i$th coordinate of $\C^n$ has weight $d_i$.

Now let $W$ be irreducible and nontrivial. No nonzero vector or linear form is $W$-invariant, so $m_j\ge1$ and $d_i\ge2$. The eigenvalues in the next lemma are due to Springer \cite[Theorem~4.2]{springer1974}.

\begin{lemma}\label{lem:deg}
Let $W\ne1$ be a finite irreducible group generated by reflections of $V=\C^n$, $n\ge1$. Let $f_i,d_i,X_j,m_j$ be as in Theorems~\ref{thm:A} and~\ref{thm:B}, and let $c\in W$ be a Coxeter element, with $v$ regular and $cv=\zeta v$, $\zeta=e^{2\pi i/h}$. Then $h$ is an integer and $2\le d_i\le h$ for all $i$. The eigenvalues of $c$ are the numbers $\zeta^{1-d_i}$; in particular $1$ is not one of them.
\end{lemma}

\begin{proof}
The $(i,j)$ entry of $(df_i(X_j))$ is invariant and homogeneous of degree $d_i-1+m_j$. Comparing its values at $v$ and $cv=\zeta v$, we see that it vanishes at $v$ unless $\zeta^{d_i-1+m_j}=1$, that is, unless $(d_i-1+m_j)/h$ is an integer. The determinant at $v$ is not $0$. So for some permutation $\sigma$ all numbers $(d_i-1+m_{\sigma(i)})/h$ are positive integers. Their sum is $n$, so each is $1$. Hence $h$ is an integer and $d_i=h+1-m_{\sigma(i)}\le h$. Differentiating $f_i(cx)=f_i(x)$ at $v$ gives $df_i(v)\circ c=\zeta^{1-d_i}\,df_i(v)$, and the $df_i(v)$ form a basis of $V^*$ because $v$ is regular.
\end{proof}

\emph{The setting.} From now on $V=\C^n$, $W$, $f=(f_1,\dots,f_n)$, $d_i$, $X_j$, $m_j$, $\Delta$, $c$, $v$ and $\zeta$ are fixed as above. So $h=(|R|+|\cA|)/n$ is an integer, $2\le d_i\le h$ for all $i$, and $\sum(d_i-1)+\sum m_j=nh$. The polynomial $\Delta$ satisfies $\Delta\circ f=\det(df_i(X_j))$ and is weighted homogeneous of weight $nh$ for the weights $d_i$ of the coordinates. We fix a $W$-invariant Hermitian inner product on $V$.

A product of $k$ reflections fixes a space of dimension at least $n-k$. So $c$ is not a product of fewer than $n$ reflections.

Put $b=f(v)$. Since $f_i(v)=f_i(cv)=\zeta^{d_i}f_i(v)$, we have $b_i=0$ unless $d_i=h$. For $a\in\C^n$ let $P_a(z)=\Delta(a+zb)$. If $z$ has weight $h$, this is weighted homogeneous of weight $nh$ in $(a,z)$. So $P_a$ has degree $n$, with constant leading coefficient $\Delta(b)\ne0$. The map $\mathrm{LL}$ sends $a$ to the roots of $P_a$.

\section{From lines to factorizations}\label{sec:label}

Let $a\in\C^n$. For $|z|$ large, substitute $x=z^{1/h}y$ in $f(x)=a+zb$, where $0<\arg z<2\pi$ in $z^{1/h}$. The equation becomes $f_i(y)=b_i+z^{-d_i/h}a_i$. As $f$ is biholomorphic near $v$, there is exactly one solution $y$ near $v$. So for $|z|$ large and $z\notin[0,\infty)$ there is a unique solution $F_a(z)$ of $f(F_a(z))=a+zb$ with $F_a(z)/z^{1/h}\to v$. It is holomorphic, and
\begin{equation}\label{eq:asym}
F_a(z)-z^{1/h}v\to0\qquad(|z|\to\infty),
\end{equation}
because $d_i\ge2$. For large $t>0$ its limits from above and below satisfy $F_a(t-i0)=cF_a(t+i0)$, because $\zeta t^{1/h}v=t^{1/h}cv$.

The covering $f$ continues solutions along every path that avoids the roots of $P_a$. Let $F_a^+$ be the continuation of $F_a$ downward along vertical lines, starting far above. It is defined at $z$ if no root lies at $z$ or vertically above it. Let $F_a^-$ be the continuation upward, starting far below, defined where no root lies at $z$ or vertically below it. Let $x$ be a real number that is not the real part of a root. On the line $\operatorname{Re}z=x$ both solve the same equation, so $F_a^-=g_xF_a^+$ there for a unique $g_x\in W$, as $W$ acts freely on regular vectors. It does not change while $x$ meets no real part of a root. It is $1$ far to the left and $c$ far to the right.

Let $U$ be the set of $a$ for which $P_a$ has $n$ distinct roots. Call $a\in U$ \emph{generic} if the roots have distinct real parts. For generic $a$ let $z_1,\dots,z_n$ be the roots with $\operatorname{Re}z_1<\dots<\operatorname{Re}z_n$, and let $1=g_0,g_1,\dots,g_n=c$ be the values of $g_x$ to the left of $z_1$, between consecutive roots, and to the right of $z_n$. The \emph{label} of $a$ is $(s_1,\dots,s_n)$ with $s_i=g_{i-1}^{-1}g_i$. So $s_1\cdots s_i=g_i$ and $s_1\cdots s_n=c$.

The next lemma is contained in \cite[Lemma~7.4]{bessis2015}.

\begin{lemma}\label{lem:refl}
In the setting of Section~\ref{sec:inv}, which uses Theorems~\ref{thm:A} and~\ref{thm:B}, the label of a generic $a$ is a factorization of $c$.
\end{lemma}

\begin{proof}
Near $z_i$ the function $F_a^+$ is defined and continuous except on the vertical segment from $z_i$ downward, and $F_a^-$ except on the segment upward. As $f$ is proper with finite fibers, $F_a^+$ and $F_a^-$ vary arbitrarily little on these slit disks if the disk is small. Let $z$ and $z'$ tend to $z_i$ from the left and from the right. Along a subsequence $F_a^+(z)$ and $F_a^+(z')$ have a common limit $y$, with $f(y)=a+z_ib$. The common limit of $F_a^-(z)=g_{i-1}F_a^+(z)$ and $F_a^-(z')=g_iF_a^+(z')$ is $g_{i-1}y=g_iy$. So $s_iy=y$.

The polynomial $\det M(a+zb)=P_a(z)$ has a simple zero at $z_i$, so $M(f(y))$ has rank $n-1$: if the rank were smaller, the determinant would vanish to order at least $2$. By \eqref{eq:M} the vectors $X_1(y),\dots,X_n(y)$ span a space of dimension at least $n-1$. They are fixed by $s_i$, as $s_iX_j(y)=X_j(s_iy)=X_j(y)$. So $s_i$ is a reflection or $1$. No $s_i$ is $1$, because $c$ is not a product of fewer than $n$ reflections.
\end{proof}

\begin{lemma}\label{lem:uniq}
In the setting of Section~\ref{sec:inv}, which uses Theorems~\ref{thm:A} and~\ref{thm:B}, if generic $a$ and $a'$ have the same roots and the same label, then $a=a'$.
\end{lemma}

\begin{proof}
Put $\Phi=f(F_a^+-F_{a'}^+)$ where these functions are defined, and $\Phi=f(F_a^--F_{a'}^-)$ where those are. Where all four are defined, $F_a^-=gF_a^+$ and $F_{a'}^-=gF_{a'}^+$ with the same $g\in W$, so the two definitions agree. As the roots have distinct real parts, every $z$ that is not a root is covered. So $\Phi$ is holomorphic outside the roots. It is bounded near them, because $f$ is proper. For $|z|$ large and $z$ not real, $\Phi(z)=f(F_a(z)-F_{a'}(z))$, which tends to $f(0)=0$ by \eqref{eq:asym}. So $\Phi$ extends to an entire function that is $0$. Hence $F_a=F_{a'}$, and $a+zb=a'+zb$.
\end{proof}

The next lemma is \cite[Lemma~5.6]{bessis2015}, with an argument of Looijenga, corrected in \cite[Lemma~4.4]{douv2024}. We give another proof.

\begin{lemma}\label{lem:zero}
In the setting of Section~\ref{sec:inv}, which uses Theorems~\ref{thm:A} and~\ref{thm:B}, if $P_a(z)=\Delta(b)z^n$, then $a=0$.
\end{lemma}

\begin{proof}
By assumption $\Delta(a+t^hb)\ne0$ for $t\ne0$. So $F_a(t^h)$, defined for $|t|$ large and $0<\arg t<2\pi/h$, continues along every path in $\C\setminus\{0\}$. For $|t|$ large the continuation is the one solution asymptotic to $tv$, so it is single valued. It is bounded near $0$, and its difference from $tv$ tends to $0$ at infinity. By Liouville's theorem it is $tv$, so $a+t^hb=f(tv)=t^hb$.
\end{proof}

\section{From factorizations to lines}\label{sec:exist}

\begin{proposition}\label{prop:exist}
In the setting of Section~\ref{sec:inv}, which uses Theorems~\ref{thm:A} and~\ref{thm:B}, let $(r_1,\dots,r_n)$ be a factorization of $c$. Then there is an $a\in U$ with roots $0,1,\dots,n-1$ and label $(r_1,\dots,r_n)$.
\end{proposition}

\begin{proof}
Put $g_l=r_1\cdots r_l$, so $g_0=1$ and $g_n=c$. Let $I_0,\dots,I_n$ be the intervals $(-\infty,0),(0,1),\dots,(n-2,n-1),(n-1,\infty)$. A \emph{section} (of the flat bundle with monodromy $r_1,\dots,r_n$) is a $V$-valued function $\varphi$ on $\C\setminus\mathbb{R}$ whose limits on the real axis satisfy $\varphi(x-i0)=g_l\,\varphi(x+i0)$ for $x\in I_l$. It is smooth or holomorphic near such an $x$ if the function equal to $\varphi$ above the axis and to $g_l^{-1}\varphi$ below it is. We construct a holomorphic section $F$ that grows slowly near $0,\dots,n-1$ and satisfies $F/z^{1/h}\to v$ at infinity, with $0<\arg z<2\pi$ in $z^{1/h}$. We use the invariant norm on $V$, so the norm of a section is continuous across the axis, and $\langle\cdot,\cdot\rangle$ is the $L^2(\C)$ inner product it defines.

\emph{An estimate.} Let $Q$ be an annulus $\rho\le|z|\le\rho'$ with $\rho>n-1$. For a smooth section $\varphi$ with compact support in $\C\setminus\{0,\dots,n-1\}$ let $\nabla\varphi=(\partial_x\varphi,\partial_y\varphi)$ be its gradient. As $c-1$ is invertible, there is a constant $K$ with $\int_Q|\varphi|\le K\int_Q|\nabla\varphi|$ for all these $\varphi$ (Appendix~\ref{app:prim}).

\emph{The holomorphic section.} Let $\chi$ be a smooth function of $|z|$ that is $0$ for $|z|\le\rho$ and $1$ for $|z|\ge\rho'$. Put $Y_0=\chi\cdot\frac1hz^{1/h-1}v$ and $\eta=\partial_xY_0+i\,\partial_yY_0$, which is bounded and supported in $Q$. By the estimate and the Cauchy--Schwarz inequality, $\nabla\varphi\mapsto\langle\varphi,\eta\rangle$ is bounded for the $L^2$ norm. By the Riesz representation theorem there is a pair $(w_1,w_2)$ in the $L^2$ closure of the gradients with $\langle\partial_x\varphi,w_1\rangle+\langle\partial_y\varphi,w_2\rangle=\langle\varphi,\eta\rangle$ for all $\varphi$. With $w=w_1-iw_2$, $Y=Y_0+w$ is holomorphic (Appendix~\ref{app:prim}). Since $w$ is $L^2$, the mean value property gives $Y=o(1/|z-j|)$ near $j=0,\dots,n-1$ and $Y-\frac1hz^{1/h-1}v=O(1/|z|)$ at infinity.

\emph{Its primitive.} Let $F$ be a primitive of $Y$ on $\C\setminus[0,\infty)$. Up to additive constants on the intervals $I_l$ it is a section, and it becomes one if we add a suitable vector (Appendix~\ref{app:prim}). By the bounds on $Y$, $F$ grows at most logarithmically at each $j$, and so does $F-z^{1/h}v$ at infinity.

\emph{The line.} The function $f_i(F)$ extends continuously across the axis, as $f_i$ is $W$-invariant. So it is holomorphic outside $0,\dots,n-1$. Its singularities there are removable, and it is $O(|z|)$ at infinity, since $d_i\le h$. So it is a polynomial of degree at most $1$, and its coefficient of $z$ is $b_i$ because $F/z^{1/h}\to v$. So $f(F(z))=a+zb$ for some $a\in\C^n$, and $F=F_a$ for $|z|$ large by uniqueness. As no $r_l$ is $1$, the $n$ roots of $P_a$ are $0,\dots,n-1$ (Appendix~\ref{app:prim}), so $a\in U$. As $F$ is a section, $F_a^-=g_lF_a^+$ on $\operatorname{Re}z=x$ for $x\in I_l$, so the label of $a$ is $(r_1,\dots,r_n)$.
\end{proof}

Conversely, if $P_a$ has the roots $0,\dots,n-1$, its label is a factorization of $c$ by Lemma~\ref{lem:refl}. By Lemma~\ref{lem:uniq} it determines $a$. So labels give a bijection
\begin{equation}\label{eq:bij}
\{a\in\C^n: P_a\text{ has the roots }0,1,\dots,n-1\}\ \longleftrightarrow\ \{\text{factorizations of }c\}.
\end{equation}

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

\emph{Part \textup{(a)}, labels near a point.} When two roots exchange the order of their real parts, the label changes by a Hurwitz move or its inverse. This is due to Looijenga \cite[Section~3]{looijenga1974} for the types $A$, $D$ and $E$ and to Bessis \cite[Lemma~6.15 and Corollary~6.20]{bessis2015} in general. Let $a_0\in U$. Number the roots $q_1,\dots,q_n$ of $P_{a_0}$ by increasing real part, and by increasing imaginary part where real parts agree. We claim that there are $t_1,\dots,t_n\in W$ and a neighborhood $N$ of $a_0$ in $U$ such that for all $a\in N$
\begin{equation}\label{eq:local}
g_x=\prod_{\operatorname{Re}q_i(a)<x}t_i\qquad\text{(in increasing order of }i)
\end{equation}
for every real $x$ that is not the real part of a root, with $q_i(a)$ the root of $P_a$ near $q_i$ (Appendix~\ref{app:local}).

\emph{Reordering.} By \eqref{eq:local}, Hurwitz moves and their inverses take the label of each generic $a\in N$ to $(t_1,\dots,t_n)$ (Appendix~\ref{app:local}).

\emph{Conclusion.} So the labels of all generic $a\in N$ are related. Generic points are dense in $U$ (Appendix~\ref{app:local}). So the Hurwitz equivalence class of the labels near a point is locally constant on $U$. The set $U$ is the complement of the zero set of a polynomial, the discriminant of $P_a$, so it is connected. Hence the labels of any two generic points are related. By Proposition~\ref{prop:exist}, any two factorizations are such labels.

\emph{Part \textup{(b)}.} The bound was shown in Section~\ref{sec:inv}. Let $W'\subseteq W$ be generated by the entries of a factorization. It contains $c$, and $v$ is regular for it. Let $d'_1,\dots,d'_n$ be the degrees of its invariants (Theorem~\ref{thm:A}, which does not need irreducibility). The last step of the proof of Lemma~\ref{lem:deg} uses only that $v$ is regular, so the eigenvalues of $c$ are the $\zeta^{1-d'_i}$ as well as the $\zeta^{1-d_i}$. After reordering, $d'_i\equiv d_i$ modulo $h$. As $1\le d_i\le h$ and $d'_i\ge1$, this gives $d'_i\ge d_i$. Hence $|W'|=\prod d'_i\ge\prod d_i=|W|$, and $W'=W$.

\emph{Part \textup{(c)}.} This count is due to Looijenga \cite[Proposition~2.4]{looijenga1974} for the types $A$, $D$ and $E$ and to Bessis \cite[Theorem~5.3]{bessis2015} in general. For $x\in V$ let $G_j(x)$ be the coefficient of $z^{n-j}$ in $P_{f(x)}(z)/\Delta(b)$. By the weights in Section~\ref{sec:inv}, $G_j$ is homogeneous of degree $jh$. If $G_1(x)=\dots=G_n(x)=0$, then $f(x)=0$ by Lemma~\ref{lem:zero}, so $x=0$. By B\'ezout's theorem $G=(G_1,\dots,G_n)$ takes each value exactly $\prod_jjh=n!\,h^n$ times, counted with multiplicity. The multiplicity is $1$ where $G$ is locally injective, so locally biholomorphic.

Take the value for which the polynomial has the roots $1,\dots,n$, and let $x$ be a preimage. Then $P_{f(x)}(0)\ne0$, so $x$ is regular and $f$ is injective near $x$. The point $f(x)$ is generic. If two points near it have the same roots, they have the same label by \eqref{eq:local}, so they are equal by Lemma~\ref{lem:uniq}. So $G$ is locally injective at $x$. Therefore there are exactly $n!\,h^n$ such preimages. As $f$ is surjective and $W$ permutes the preimages freely, they lie over $n!\,h^n/|W|$ points $a$ for which $P_a$ has the roots $1,\dots,n$. Replacing $a$ by $a+b$ lowers all roots by $1$. So as many points $a$ have the roots $0,\dots,n-1$, and by \eqref{eq:bij} there are as many factorizations. \qed

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main}, Lemmas~\ref{lem:deg}--\ref{lem:zero}, Proposition~\ref{prop:exist}, \eqref{eq:bij} and \eqref{eq:local} are proved in Lean from Theorems~\ref{thm:A} and~\ref{thm:B}. The case of B\'ezout's theorem used for (c) is also proved there. Files and build instructions are at
\begin{center}\footnotesize\url{https://github.com/6/clank-lab/tree/coxeter-factorizations-v1/results/coxeter-factorizations}\end{center}

In \texttt{Challenge.lean}, which has all definitions, \texttt{Setting W c} says that $n\ge1$ and that $W$ and $c$ are as in Theorem~\ref{thm:main}, and \texttt{Factorization W c t} that the list \texttt{t} is a factorization of $c$.

\needspace{14\baselineskip}
The three parts are
\begin{verbatim}
theorem part_a (A : TheoremA) (B : TheoremB) (S : Setting W c)
    (ht : Factorization W c t) (ht' : Factorization W c t') :
    Relation.EqvGen Move t t'
theorem part_b (A : TheoremA) (B : TheoremB) (S : Setting W c) :
    (∀ t, Factorization W c t → Subgroup.closure {s | s ∈ t} = W) ∧
    ∀ t : List (GLn n), (∀ s ∈ t, s ∈ reflections W) → t.prod = c → n ≤ t.length
theorem part_c (A : TheoremA) (B : TheoremB) (S : Setting W c) :
    {t | Factorization W c t}.Finite ∧ {t | Factorization W c t}.Nonempty ∧
    ({t | Factorization W c t}.ncard : ℝ) = n.factorial * h W ^ n / Nat.card W
\end{verbatim}
Here \texttt{EqvGen Move} is the equivalence relation generated by Hurwitz moves, and \texttt{ncard} counts elements. \texttt{TheoremA} and \texttt{TheoremB}, which Lean assumes, are Theorems~\ref{thm:A} and~\ref{thm:B}, with the product formulas for the two determinants weakened to the statement that they vanish exactly on the mirrors. The proof uses only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\begin{appendices}
\section{Labels near a point and Hurwitz moves}\label{app:local}

We use the notation of the proof of part (a).

\emph{Labels near a point.} We prove \eqref{eq:local}. Choose $\delta>0$ such that different real parts of the $q_i$, and different imaginary parts of roots with the same real part, are at least $8\delta$ apart. Let $N$ be a ball around $a_0$ such that $|q_i(a)-q_i|<\delta$ for $a\in N$. Let $Q_i$ be the square with center $q_i$, side $4\delta$ and sides parallel to the axes. Continue $F_a^+$ from the upper left corner of $Q_i$ to the lower right corner, once through the lower left corner and once through the upper right corner. The first result is $t_i$ times the second for some $t_i\in W$. For $a\in N$ no root meets these paths or the vertical line above the upper left corner, so $t_i$ does not depend on $a$.

Now take the roots $q_i$ with one common real part $p$, and let $|x-p|\le2\delta$. Outside the squares $Q_i$, continue $F_a^+$ horizontally from $p-2\delta+iy$ to $x+iy$. The result is $u_yF_a^+(x+iy)$ for some $u_y\in W$, and $u_y=1$ far up. When $y$ moves down past $Q_i$, $u_y$ is multiplied by $t_i$ on the left if $\operatorname{Re}q_i(a)<x$, and does not change otherwise. On the way down the squares come in decreasing order of $i$, because roots with the same real part are numbered by increasing imaginary part. So far down $u_y$ is the product of these $t_i$ in increasing order, and $g_x$ is $g_{p-2\delta}$ times this product. Passing the different real parts $p$ from left to right gives \eqref{eq:local}.

\emph{Reordering.} Let $a\in N$ be generic with label $(s_1,\dots,s_n)$, and let $q_{l_1}(a),\dots,q_{l_n}(a)$ be its roots by increasing real part. By \eqref{eq:local}, $s_1\cdots s_k$ is the product of the $t_i$ with $i\in\{l_1,\dots,l_k\}$, in increasing order. This determines the $s_k$. We show by induction on $n$ that Hurwitz moves and their inverses take $(s_1,\dots,s_n)$ to $(t_1,\dots,t_n)$. Let $l_p=n$, and let $(s_1',\dots,s_{n-1}')$ be the tuple obtained in the same way when the index $n$ is left out. As $t_n$ comes last in every product,
\[
(s_1,\dots,s_n)=(s_1',\dots,s_{p-1}',\,t_n,\,t_n^{-1}s_p't_n,\dots,t_n^{-1}s_{n-1}'t_n).
\]
Inverse Hurwitz moves carry $t_n$ to the end and give $(s_1',\dots,s_{n-1}',t_n)$. By induction the first $n-1$ entries can be taken to $(t_1,\dots,t_{n-1})$.

\emph{Generic points.} Let $a\in U$. For $|\omega|=1$, replacing each $a_i$ by $\omega^{d_i}a_i$ multiplies the roots by $\omega^h$, and for $\omega\ne1$ close to $1$ their real parts become distinct. So generic points are dense in $U$.

\needspace{8\baselineskip}
\section{Details of the construction of the line}\label{app:prim}

We use the notation of the proof of Proposition~\ref{prop:exist}.

\emph{The estimate.} Let $\varphi$ be a smooth section with compact support in $\C\setminus\{0,\dots,n-1\}$. On a circle $|z|=s$ in $Q$ let $\varphi(\theta)$, $-\pi\le\theta\le\pi$, be the branch of $\varphi$ continued from the point $-s$. Going once around turns it into its image under $c$, so
\[
(c-1)\varphi(-\pi)=\int_{-\pi}^{\pi}\varphi'(\theta)\,d\theta,\qquad |\varphi'(\theta)|\le s\,|\nabla\varphi| .
\]
As $c-1$ is invertible by Lemma~\ref{lem:deg}, $|\varphi(-\pi)|$ is at most a constant times $\int_{-\pi}^{\pi}|\varphi'|$. Since $|\varphi(\theta)-\varphi(-\pi)|\le\int_{-\pi}^{\pi}|\varphi'|$, the same holds for every $|\varphi(\theta)|$. Integrating over the circle and then over $s$ gives $\int_Q|\varphi|\le K\int_Q|\nabla\varphi|$ with $K$ independent of $\varphi$.

\emph{Holomorphy.} The equation for $(w_1,w_2)$ says that $\partial_xw_1+\partial_yw_2=-\eta$ weakly. Every gradient satisfies $\partial_y(\partial_x\varphi)=\partial_x(\partial_y\varphi)$, and this passes to the $L^2$ closure, so $\partial_yw_1=\partial_xw_2$ weakly. For $w=w_1-iw_2$ these two equations give
\[
\partial_xw+i\,\partial_yw=(\partial_xw_1+\partial_yw_2)+i\,(\partial_yw_1-\partial_xw_2)=-\eta=-(\partial_xY_0+i\,\partial_yY_0)
\]
weakly. So $\partial_xY+i\,\partial_yY=0$ weakly, and $Y=Y_0+w$ is holomorphic by Weyl's lemma.

\emph{The primitive.} We show that the primitive $F$ of $Y$ becomes a section if we add a suitable vector to it. On $I_l$ we have $F(x-i0)=g_lF(x+i0)+k_l$ with constants $k_l\in V$, and $k_0=0$. If a linear form $\ell$ satisfies $\ell\circ g_{l-1}=\ell\circ g_l$, then $\ell(g_lY)$ above the axis and $\ell(Y)$ below it form one function near $l-1$. Its singularity at $l-1$ is removable, as $Y=o(1/|z-(l-1)|)$. So it has a holomorphic primitive near $l-1$, which differs by constants from $\ell(g_lF)$ above the axis and from $\ell(F)$ below it. Comparing them on $I_{l-1}$ and on $I_l$ gives $\ell(k_{l-1})=\ell(k_l)$. So $k_l-k_{l-1}$ lies in the image of $g_l-g_{l-1}=g_{l-1}(r_l-1)$, which is a line. Adding $u\in V$ to $F$ adds $(1-g_l)u$ to $k_l$. As $1-c$ is invertible, we can reach $k_n=0$, and $k_0$ stays $0$. These $n$ lines span the image of $g_n-g_0=c-1$, which is $V$, so they are independent. The differences $k_l-k_{l-1}$ add up to $k_n-k_0=0$, so all are $0$ and $F$ is a section.

\emph{The roots.} Suppose $P_a(l-1)\ne0$ for some $l\le n$. Then $a+zb$ has a holomorphic lift $L$ near $l-1$ that equals $F$ above the axis. Below the axis $F$ equals both $g_{l-1}L$ and $g_lL$, and $L$ has regular values, so $r_l=1$, a contradiction. So $0,\dots,n-1$ are the $n$ roots of $P_a$.
\end{appendices}

\end{document}